\documentclass[11pt,a4paper]{amsart}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage{hyperref}
\newcommand{\AuthorName}{Boneng Yang}

\newcommand{\Q}{\mathbb Q}
\newtheorem{lemma}{Lemma}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}

\begin{document}

\title{Partitioning spaces by \texorpdfstring{$\Q$}{Q}}

\author{\AuthorName}
\address{School of Mathematical Sciences and LPMC, Nankai University,
  Tianjin 300071, P.R. China}
\email{parabox11@163.com}


\begin{abstract}
We give a short new proof that the rational line $\Q$ partitions every
crowded metrizable space, and weaken $T_3$ to $T_2$ in Wang's theorem
for crowded first-countable hereditarily meta-Lindel\"of spaces. For
hereditarily paracompact linearly ordered topological spaces, we
characterize when the space can be partitioned into ordinary copies of
$\Q$ and when it can be partitioned into order-preserving copies of
$\Q$. Finally, a crowded linearly ordered topological space is first
countable if and only if every crowded subspace is a union of copies of
$\Q$, and is first countable and paracompact if and only if every
crowded subspace admits a partition into copies of $\Q$.
\end{abstract}

\maketitle
\section{Introduction}
A topological space is \emph{crowded} if it has no isolated points.
Since every finite Hausdorff space is discrete, $\aleph_0$ is the least
possible cardinality of a nonempty crowded Hausdorff space. By
Sierpi\'nski's theorem (Lemma~\ref{sierpinski}), every nonempty
countable crowded metrizable space is homeomorphic to the rational line
$\Q$, making $\Q$ the unique metrizable building block of crowdedness.
It is therefore natural to ask which crowded spaces can be partitioned
into homeomorphic copies of $\Q$. We call such a partition a
\emph{$\Q$-partition} and say that $\Q$ \emph{partitions} the space.

The systematic study of topological partitions was initiated by Bankston
and McGovern \cite{BM79}, who proved that $\Q$ partitions every crowded
first-countable hereditarily Lindel\"of $T_3$ space
\cite[Theorem~1.4(a)]{BM79}. In particular, $\Q$ partitions every
crowded separable metrizable space, and they asked whether separability
could be dropped \cite[Corollary~1.5 and Question~1.6]{BM79}. Wang
\cite{W81} answered affirmatively for all crowded metrizable spaces, and
later unified both results by showing that $\Q$ partitions every crowded
first-countable hereditarily meta-Lindel\"of $T_3$ space
\cite[Theorem~1]{W84}. In the same paper, Wang also stated a criterion
for hereditarily meta-Lindel\"of orderable spaces to admit a
$\Q$-partition, namely crowdedness and first countability
\cite[Theorem~3]{W84}.

The purpose of this note is to simplify, strengthen, and refine these
results. In Section~\ref{short}, we give a short new proof of Wang's
theorem for metrizable spaces using fixed-point-free involutions and
locally countable graphs. In Section~\ref{extension}, we weaken $T_3$
to $T_2$ in Wang's general theorem via a direct argument that avoids
transfinite induction on the Cantor--Bendixson rank. In
Section~\ref{ordered}, we revisit \cite[Theorem~3]{W84} for orderable
spaces, showing that the necessity of first countability depends on
distinguishing ordinary copies of $\Q$ from order-preserving ones, and
obtain characterizations for both kinds of partitions. We also show
that first countability and paracompactness of a crowded linearly
ordered topological space (LOTS) are characterized by covering and
partitioning all of its crowded subspaces by copies of $\Q$.

Throughout, we write $T_2$ for Hausdorff and $T_3$ for regular
Hausdorff. An indexed family $(A_s)_{s\in S}$ is \emph{point-countable}
if $\{s\in S:x\in A_s\}$ is countable for every $x$, and a space is
\emph{meta-Lindel\"of} (\emph{pointwise para-Lindel\"of} in \cite{W84})
if every open cover has a point-countable open refinement. We use
\emph{component} and \emph{neighbor} in the graph-theoretic sense.

\section{Simplifying Wang's proof for metrizable spaces}\label{short}

As in Wang \cite{W81,W84}, our arguments rely on the metrizable form of
Sierpi\'nski's theorem (see \cite{S20} for the original Euclidean
version, and \cite[Theorem~1]{C20} for a short modern proof of the
following statement).

\begin{lemma}[Sierpi\'nski]\label{sierpinski}
Every nonempty countable crowded metrizable space is homeomorphic to $\Q$.
\end{lemma}

\begin{lemma}\label{smallparts}
Let $(X,d)$ be a nonempty crowded metric space. For every $\varepsilon>0$,
$X$ can be partitioned into infinite sets of diameter less than $\varepsilon$.
\end{lemma}
\begin{proof}
Put $r=\varepsilon/3$ and choose a maximal set $D\subseteq X$ with
$d(a,b)\ge r$ for distinct $a,b\in D$. The open balls $B(a,r/2)$
($a\in D$) are pairwise disjoint, and the balls $B(a,r)$ cover $X$
by maximality. Extend $(B(a,r/2))_{a\in D}$ to a partition
$(P_a)_{a\in D}$ of $X$ with $B(a,r/2)\subseteq P_a\subseteq B(a,r)$
by assigning each remaining point $x\in X\setminus\bigcup_{a\in D}B(a,r/2)$
to one $a\in D$ with $d(x,a)<r$. Each $P_a$ is infinite because $X$ is
crowded, and its diameter is at most $2r<\varepsilon$.
\end{proof}

\begin{corollary}\label{pairing}
Let $(X,d)$ be a nonempty crowded metric space. For every $\varepsilon>0$
there is an involution $f$ of the underlying set of $X$ such that
$0<d(x,f(x))<\varepsilon$ for all $x\in X$.
\end{corollary}
\begin{proof}
Take a partition $\mathcal P$ as in Lemma~\ref{smallparts}.
Partition each $P\in\mathcal P$ into pairs and let $f$ interchange
the two points of each pair.
\end{proof}

\begin{theorem}[Wang {\cite[p.~332]{W81}}]\label{metric}
Every crowded metrizable space $X$ admits a $\Q$-partition.
\end{theorem}
\begin{proof}
Assume $X\ne\varnothing$ and fix a compatible metric $d$.
For each $n\ge1$ apply Corollary~\ref{pairing} with $\varepsilon=2^{-n}$
to obtain a fixed-point-free involution $f_n$. Regarded as relations on
$X$, the $f_n$ have a symmetric and irreflexive union
$\bigcup_{n\ge1}f_n$, which defines a graph on $X$.

Each vertex $x$ has at most countably many neighbors $f_n(x)$, so the graph is locally countable.
Thus each component is countable. Since $0<d(x,f_n(x))<2^{-n}$, each
component is crowded. By Lemma~\ref{sierpinski} the components form a
$\Q$-partition of $X$.
\end{proof}

\section{Strengthening Wang's theorem for meta-Lindel\"of spaces}\label{extension}

The $T_3$ case of Lemma~\ref{tree} was proved by Bankston and McGovern
\cite[p.~217]{BM79} and stated separately by Wang \cite[Lemma~2]{W81}.

\begin{lemma}\label{tree}
Every point of a crowded first-countable $T_2$ space $X$ lies in a copy of $\Q$.
\end{lemma}
\begin{proof}
Fix $p\in X$ and a decreasing open local base $(B_n(x))_{n<\omega}$ at
each $x\in X$. We construct increasing finite sets $F_n\subseteq X$ and, at each
stage $n$, pairwise disjoint open neighborhoods $U_n(x)$ of the points
$x\in F_n$.

Start with $F_0=\{p\}$ and $U_0(p)=X$. At stage $n$, choose
$y_x\in U_n(x)\setminus\{x\}$ for each $x\in F_n$ and put
$F_{n+1}=F_n\cup\{y_x:x\in F_n\}$. For each such pair the Hausdorff
property gives disjoint open neighborhoods of $x$ and $y_x$ satisfying
\[
 U_{n+1}(x)\subseteq U_n(x)\cap B_n(x),
 \qquad U_{n+1}(y_x)\subseteq U_n(x).
\]
Put $D=\bigcup_{n<\omega}F_n$.

For each $m<\omega$ and $x\in F_m$, $(U_n(x))_{m\le n<\omega}$ is an
open local base at $x$, and each $D\cap U_n(x)$ ($m\le n<\omega$) is
not a singleton. Hence $D$ is crowded.

For each $n$, $\{D\cap U_n(x) : x\in F_n\}$ is a partition of $D$.
These sets are therefore clopen in $D$. Thus $D$ has a countable clopen
base $\{D\cap U_n(x): n<\omega,\;x\in F_n\}$. Having a clopen base, $D$
is regular; being also Hausdorff and second countable, $D$ is
metrizable by the Urysohn metrization theorem, so $D\cong\Q$ by
Lemma~\ref{sierpinski}.
\end{proof}

\begin{lemma}\label{refine}
If a space has a point-countable cover by copies of $\Q$, then $\Q$ partitions it.
\end{lemma}
\begin{proof}
Let $(Q_i)_{i\in I}$ be such a cover. Define a graph on $I$ by
declaring distinct vertices $i,j\in I$ adjacent if and only if
$Q_i\cap Q_j\ne\varnothing$. Since $\Q$ is countable and the cover is
point-countable, the graph is locally countable. Its components $C$ are
therefore countable, and the sets $X_C=\bigcup_{i\in C}Q_i$ partition
the space. It suffices to partition every $X_C$. Fix a component $C$.

For each $i\in C$ choose a countable base
$\mathcal B_i$ of nonempty open sets in $Q_i$. Enumerate all pairs
$(i,B)$ with $i\in C$ and $B\in\mathcal B_i$, and recursively pick
distinct points $x_{i,B}\in B$ (possible since each $B$ is infinite).
Then the sets $D_i=\{x_{i,B}:B\in\mathcal B_i\}$ ($i\in C$) are
pairwise disjoint, and each $D_i$ is dense in $Q_i$.

Extend $(D_i)_{i\in C}$ to a partition $(P_i)_{i\in C}$ of $X_C$ with
$D_i\subseteq P_i\subseteq Q_i$ by assigning each remaining point
$x\in X_C\setminus\bigcup_{i\in C}D_i$ to one $i\in C$ with $x\in Q_i$.
Each $P_i$ is then dense in $Q_i$, hence nonempty, countable, crowded,
and metrizable, so $P_i\cong\Q$ by Lemma~\ref{sierpinski}.
\end{proof}

The next corollary generalizes \cite[Lemma~4]{W84}, requiring only that
the space be meta-Lindel\"of.

\begin{corollary}\label{opencover}
Let $X$ be a meta-Lindel\"of space and $\mathcal U$ an open cover of $X$.
If $\Q$ partitions each member of $\mathcal U$, then $\Q$ partitions $X$.
\end{corollary}
\begin{proof}
Take a point-countable open refinement $\mathcal V$ of $\mathcal U$.
For each $V\in\mathcal V$ choose $U_V\in\mathcal U$ with $V\subseteq U_V$
and a $\Q$-partition $\mathcal P_V$ of $U_V$. The nonempty intersections
of $V$ with the $\Q$-copies in $\mathcal P_V$ form a $\Q$-partition
of $V$, since every nonempty open subset
of $\Q$ is homeomorphic to $\Q$. Together these partitions give a
point-countable cover of $X$ by copies of $\Q$, so Lemma~\ref{refine} applies.
\end{proof}

We now weaken $T_3$ to $T_2$ in \cite[Theorem~1]{W84}.

\begin{theorem}\label{main}
Every crowded first-countable hereditarily meta-Lindel\"of $T_2$ space
$X$ admits a $\Q$-partition.
\end{theorem}
\begin{proof}
Suppose for a contradiction that $X$ admits no $\Q$-partition. Let $G$
be the union of all open subsets of $X$ that admit a $\Q$-partition.
Since $X$ is hereditarily meta-Lindel\"of, $G$ is meta-Lindel\"of, so
Corollary~\ref{opencover} gives a $\Q$-partition of $G$.

Extend this partition to a maximal family $\mathcal P$ of pairwise
disjoint copies of $\Q$ in $X$, and put $S=X\setminus\bigcup\mathcal P$.
Then $S$ is nonempty and disjoint from $G$.

If $S$ were crowded, Lemma~\ref{tree} would yield a copy of $\Q$ in
$S$, contradicting the maximality of $\mathcal P$.

If $S$ has an isolated point $p$, choose an open neighborhood $U$ of
$p$ in $X$ with $U\cap S=\{p\}$. The nonempty intersections $U\cap Q$
($Q\in\mathcal P$) form a $\Q$-partition of $U\setminus\{p\}$. Since $U$ is open in $X$, it is
crowded, so Lemma~\ref{tree} gives a copy of $\Q$ in $U$ containing $p$.
Adding this copy yields a cover of $U$ by copies of $\Q$ in which every
point lies in at most two members, so $U$ admits a $\Q$-partition by
Lemma~\ref{refine}. Thus $p\in U\subseteq G$,
contradicting $p\in S$.
\end{proof}

\section{Revisiting Wang's criterion for orderable spaces}\label{ordered}

In \cite[Theorem~3]{W84}, Wang claims that a hereditarily
meta-Lindel\"of LOTS admits a $\Q$-partition if and only if it is
crowded and first countable. (In his abstract he assumes hereditary
paracompactness and introduces Theorem~3 as ``more general''
\cite[p.~7]{W84}, though the two hypotheses actually coincide on
orderable spaces.) Sufficiency follows from Theorem~\ref{main}, but
Wang's proof of necessity \cite[pp.~7--8]{W84} assumes that each point
$x$ of a $\Q$-copy is approached in that copy from \emph{both} sides,
overlooking that $x$ may be approached in that copy from only one side
(for instance, when $x$ is an endpoint of the copy).

To analyze this precisely, recall that a \emph{generalized ordered
space} (GO-space) is a linearly ordered set whose topology refines the
order topology and has a base of convex sets---equivalently, a topology
obtained from the order topology by declaring some closed rays open
\cite[(2.1)--(2.2)]{L71}. Every subspace of a LOTS is a GO-space in the
inherited order. By Lutzer \cite[Theorem~4.2]{L71}, meta-Lindel\"ofness
and paracompactness coincide on GO-spaces, and hence so do their
hereditary versions; on a first-countable LOTS, paracompactness is
already hereditary \cite[Proposition~C]{L74}.

Now let $P$ be a nonempty countable subspace of a LOTS $L$. Its
subspace topology is a GO-topology with a subbase consisting of open
rays and certain closed rays having endpoints in $P$, so $P$ is second
countable; being $T_3$ as a subspace of $L$, it is metrizable. By
Lemma~\ref{sierpinski}, $P$
is a copy of $\Q$ if and only if it is crowded---equivalently, every
$x\in P$ is the limit of a sequence in $P\setminus\{x\}$ from \emph{at
least one side}. The side may depend on $x$; indeed, Sierpi\'nski
\cite[p.~16]{S20} already exhibited a copy of $\Q$ in $\mathbb R$ in
which every point is a limit from only one side.

By contrast, we call $P$ an \emph{order-preserving copy} of $\Q$ if
there is an increasing homeomorphism $\Q\to P$. This holds precisely
when every $x\in P$ is approached in $P$ by sequences from \emph{both
sides}. Necessity is immediate. Conversely, if every $x\in P$ is
approached from both sides in $P$, then $P$ is densely ordered without
endpoints, and every convex neighborhood of $x$ in $L$ contains an
interval $(u,v)\cap P$ with $u,v\in P$ and $u<x<v$. Thus the subspace
and order topologies on $P$ coincide, and Cantor's theorem on countable
dense linear orders yields an increasing homeomorphism $\Q\to P$.

To express these conditions inside $L$, write $\operatorname{cf}(x)$
for the cofinality of $(\leftarrow,x)$ and $\operatorname{ci}(x)$ for
the coinitiality of $(x,\rightarrow)$ at $x\in L$, with the convention
that an empty ray gives $0$ and an immediate neighbor gives $1$. Thus
$\operatorname{cf}(x)=\omega$ precisely when a sequence in $L$
converges to $x$ from the left, and dually for $\operatorname{ci}(x)$.
Moreover, $L$ is first countable if and only if
$\operatorname{cf}(x)\le\omega$ and $\operatorname{ci}(x)\le\omega$ for
all $x\in L$, while being densely ordered without endpoints excludes
$0$ and $1$; hence $\operatorname{cf}(x)=\operatorname{ci}(x)=\omega$
for all $x\in L$ says precisely that $L$ is first countable and densely
ordered without endpoints.

\begin{example}\label{sum}
A hereditarily paracompact LOTS admitting a $\Q$-partition need not be
first countable, even if it is densely ordered without endpoints.
Indeed, give the order sum
\[
 L=\Bigl(\sum_{\alpha<\omega_1}\Q_\alpha\Bigr)+\Q_{\ge0}
\]
the order topology, where each $\Q_\alpha$ carries the usual order of
$\Q$. Clearly $L$ is densely ordered without endpoints, and the
summands form a $\Q$-partition of $L$. Let $p$ be the least point of
$\Q_{\ge0}$. Every countable subset of $(\leftarrow,p)$ has an upper
bound strictly below $p$, so $\operatorname{cf}(p)=\omega_1$ while
$\operatorname{ci}(p)=\omega$; hence $L$ is not first countable at $p$
(and no order-preserving copy of $\Q$ contains $p$).

To see that $L$ is hereditarily paracompact, let $Y\subseteq L$. If
$p\in Y$, then any open set in $L$ containing $p$ misses only countably
many points of $L$, so $Y$ is regular and Lindel\"of, hence
paracompact. Otherwise $Y\subseteq L\setminus\{p\}$, which is the
topological sum of the $\Q_\alpha$ and $\Q_{>0}$ and is therefore
metrizable.
\end{example}

\begin{theorem}\label{order}
Let $L$ be a hereditarily paracompact LOTS\@.
\begin{enumerate}
\item[\textup{(a)}] The following are equivalent.
\begin{enumerate}
\item[\textup{(i)}] $L$ admits a $\Q$-partition.
\item[\textup{(ii)}] Every point of $L$ belongs to a copy of $\Q$ in $L$.
\item[\textup{(iii)}] For each $x\in L$, $\operatorname{cf}(x)=\omega$
\emph{or} $\operatorname{ci}(x)=\omega$.
\end{enumerate}
\item[\textup{(b)}] The following are equivalent.
\begin{enumerate}
\item[\textup{(i)}] $L$ admits a partition into order-preserving copies of $\Q$.
\item[\textup{(ii)}] Every point of $L$ belongs to an order-preserving copy of $\Q$ in $L$.
\item[\textup{(iii)}] For each $x\in L$, $\operatorname{cf}(x)=\omega$
\emph{and} $\operatorname{ci}(x)=\omega$.
\end{enumerate}
\end{enumerate}
\end{theorem}
\begin{proof}
For both kinds of copies, \textup{(i)} implies \textup{(ii)}, and
\textup{(ii)} implies \textup{(iii)} by the preceding discussion.

Assume \textup{(a)(iii)}. For each $x\in L$, choose a closed ray
$R_x\in\{(\leftarrow,x],[x,\rightarrow)\}$ such that
$\operatorname{cf}(x)=\omega$ if $R_x=(\leftarrow,x]$ and
$\operatorname{ci}(x)=\omega$ if $R_x=[x,\rightarrow)$. Let $\tau$ be
the GO-topology on $L$ generated by the order topology together with
$\{R_x:x\in L\}$. If $R_x=(\leftarrow,x]$, then there is a strictly
increasing sequence $(x_n)_{n<\omega}$ cofinal in $(\leftarrow,x)$, so
$\{(x_n,x]:n<\omega\}$ is an open local base at $x$ in $(L,\tau)$; the
case $R_x=[x,\rightarrow)$ is symmetric. It follows that $(L,\tau)$ is
crowded and first countable.

By Lutzer \cite[Theorem~4.10]{L71}, hereditary paracompactness of the
order topology passes to every GO-topology on the same order, so
$(L,\tau)$ is hereditarily paracompact and hence hereditarily
meta-Lindel\"of. Theorem~\ref{main} therefore gives a $\Q$-partition
$\mathcal P$ of $(L,\tau)$. Since $\tau$ refines the order topology,
each $Q\in\mathcal P$ remains countable and crowded---and hence a copy
of $\Q$---in the order topology.

Assume \textup{(b)(iii)}. Apply the preceding construction twice: first
with $R_x=(\leftarrow,x]$ for every $x\in L$ to obtain a $\Q$-partition
$\mathcal P_-$, and then with $R_x=[x,\rightarrow)$ for every $x\in L$
to obtain a $\Q$-partition $\mathcal P_+$. For each $x\in L$, let
$Q_-(x)\in\mathcal P_-$ and $Q_+(x)\in\mathcal P_+$ be the unique parts
containing $x$. Define a graph on $L$ by declaring distinct $x,y\in L$
adjacent if and only if
\[
 Q_-(x)=Q_-(y) \qquad\text{or}\qquad Q_+(x)=Q_+(y).
\]
This graph is locally countable, so every component $C$ is countable.
For each $x\in C$, we have $Q_-(x)\cup Q_+(x)\subseteq C$, so $x$ is
approached in $C$ by sequences from both sides. Thus each component $C$
is an order-preserving copy of $\Q$, proving \textup{(b)(i)}.
\end{proof}

One can also repair Wang's criterion without restricting to
order-preserving copies, by passing from $L$ to all of its crowded
subspaces. In Example~\ref{sum}, the closed ray $(\leftarrow,p]$ is
crowded, yet no copy of $\Q$ inside it contains $p$. Requiring every
crowded subspace to be covered by copies of $\Q$ therefore recovers
first countability, and requiring every crowded subspace to admit a
$\Q$-partition recovers paracompactness as well.

\begin{theorem}\label{hereditary}
Let $L$ be a crowded LOTS\@.
\begin{enumerate}
\item[\textup{(a)}] Every crowded subspace of $L$ is a union of
copies of $\Q$ if and only if $L$ is first countable.
\item[\textup{(b)}] Every crowded subspace of $L$ can be partitioned
into copies of $\Q$ if and only if $L$ is first countable and
paracompact.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Part \textup{(a)}.} If $L$ is first countable, Lemma~\ref{tree}
applies to every crowded subspace. Conversely, suppose
$\operatorname{cf}(x)>\omega$ for some $x\in L$. Since $L$ is crowded
and $\operatorname{cf}(x)>1$, the ray $R=(\leftarrow,x]$ is
crowded; yet no sequence in $R\setminus\{x\}$ converges to $x$, so no
copy of $\Q$ in $R$ contains $x$. The case $\operatorname{ci}(x)>\omega$
is symmetric.

\emph{Sufficiency in \textup{(b)}.} If $L$ is first countable and
paracompact, then $L$ is hereditarily meta-Lindel\"of by
\cite[Proposition~C]{L74}, so Theorem~\ref{main} applies to every
crowded subspace of $L$.

\emph{Necessity in \textup{(b)}.} Suppose $\Q$ partitions every crowded
subspace of $L$; then $L$ is first countable by \textup{(a)}. Suppose
for a contradiction that $L$ is not paracompact. By the
Engelking--Lutzer characterization \cite[Theorem~2.3]{EL77}, there is a
homeomorphism $h\colon S\to F$ from a stationary subset $S$ of a regular
uncountable cardinal $\kappa$ onto a closed subspace $F$ of $L$. Write
$x_\alpha=h(\alpha)$ for $\alpha\in S$. The set $T$ of nonisolated
points of $S$ is stationary in $\kappa$, since the limit points of $S$
in $\kappa$ form a closed unbounded set.

We construct $B_\alpha\ni x_\alpha$ for each $\alpha\in S$, enlarging each
isolated point of $F$ to a copy of $\Q$: for each $\alpha\in S\setminus T$,
choose a convex open neighborhood $U_\alpha$ of $x_\alpha$ in $L$ with
$\overline{U_\alpha}\cap F=\{x_\alpha\}$, and use Lemma~\ref{tree} to
pick a copy $B_\alpha$ of $\Q$ in $U_\alpha$ containing $x_\alpha$; for
each $\alpha\in T$, put $B_\alpha=\{x_\alpha\}$.

Put $Y=\bigcup_{\alpha\in S}B_\alpha$. Then $Y\supseteq F$ is crowded.

We construct for each $\delta\in T$ an open neighborhood
$W_\delta$ of $x_\delta$ in $L$ such that
\[
 W_\delta\cap Y\subseteq
 \{x_\delta\}\cup\bigcup_{\substack{\alpha\in S\\\alpha<\delta}}B_\alpha.\tag{*} \label{eq:star}
\]
Fix $\delta\in T$. Since $S\cap[0,\delta]$ is open in $S$, choose a
convex open neighborhood $V_\delta$ of $x_\delta$ in $L$ with
$V_\delta\cap F\subseteq \{x_\alpha:\alpha\in S,\;\alpha\le\delta\}$, and set
\[
 A_\delta=\{\alpha\in S\setminus T:\alpha>\delta\text{ and }U_\alpha\cap V_\delta\ne\varnothing\}.
\]
Every $\alpha\in A_\delta$ satisfies $x_\alpha\notin V_\delta$; by convexity
of $V_\delta$, either $x_\alpha<v$ for all $v\in V_\delta$ or $v<x_\alpha$ for all
$v\in V_\delta$. At most one $\alpha\in A_\delta$ has $x_\alpha$ above $V_\delta$: if
$\alpha,\beta\in A_\delta$ satisfy $v<x_\alpha<x_\beta$ for all
$v\in V_\delta$, then picking $v\in U_\beta\cap V_\delta$ gives $x_\alpha\in U_\beta$
by convexity of $U_\beta$, contradicting
$U_\beta\cap F=\{x_\beta\}$. Symmetrically, at most one
$\alpha\in A_\delta$ has $x_\alpha$ below $V_\delta$, so $|A_\delta|\le2$. Since
$x_\delta\notin\overline{U_\alpha}$ for every $\alpha\in A_\delta$, the
set $W_\delta=V_\delta\setminus\bigcup_{\alpha\in A_\delta}\overline{U_\alpha}$
is an open neighborhood of $x_\delta$ in $L$ satisfying \eqref{eq:star}.

Fix a $\Q$-partition $\mathcal P$ of $Y$. For each $\delta\in T$, let
$Q_\delta\in\mathcal P$ be the $\Q$-copy containing $x_\delta$. Since
$Q_\delta$ is crowded, $Q_\delta\cap W_\delta$ contains a point other
than $x_\delta$, so by \eqref{eq:star} we may choose $f(\delta)\in S$
with $f(\delta)<\delta$ and $Q_\delta\cap B_{f(\delta)}\ne\varnothing$.
This defines a regressive function $f\colon T\to S\subseteq\kappa$. By
Fodor's lemma, pick $\gamma\in S$ such that $f^{-1}(\{\gamma\})$ is
stationary.

The family
$\mathcal P_\gamma=\{Q\in\mathcal P:Q\cap B_\gamma\ne\varnothing\}$ is
countable because $B_\gamma$ is countable and $\mathcal P$ is pairwise
disjoint. Whenever $f(\delta)=\gamma$, we have
$Q_\delta\in\mathcal P_\gamma$ and hence
$x_\delta\in\bigcup\mathcal P_\gamma$. Since $\bigcup\mathcal P_\gamma$
is countable and $h$ is injective, $f^{-1}(\{\gamma\})$ is countable,
contradicting the stationarity of $f^{-1}(\{\gamma\})$.
\end{proof}

\section*{Acknowledgments and AI use}
The author thanks Longyun Ding for helpful discussions and suggestions.
Generative AI tools were used extensively throughout this work,
including for literature search, proof exploration and verification,
and drafting and editing of the manuscript. All results, proofs, and
references have been independently verified by the author, who takes
full responsibility for the paper's content and accuracy.

\end{document}